\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\usepackage[a4paper,textwidth=151mm,textheight=224mm,centering]{geometry}
\usepackage[colorlinks=true,citecolor=blue,urlcolor=blue,linkcolor=blue]{hyperref}
\hypersetup{pdftitle={Finiteness of planar coorbital configurations},pdfauthor={Kefeng Liu and Yangshanshan Liu},pdflang={en}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newcommand{\ii}{\mathrm i}
\newcommand{\R}{\mathbb R}

\title{Finiteness of planar coorbital configurations}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}

\begin{document}
\begin{abstract}
For $n\ge2$ labelled satellites with prescribed positive mass ratios, Hall's angular equations have finitely many collision-free solutions modulo rotation. After fixing the rotation, each physical solution is isolated in the complex equations with signed chords on the branch through the positive chord lengths. On any algebraic curve of signed solutions the two angular moments $P$ and $Q$ vanish, leaving a potential strictly convex on each real chamber. For every compact $K\subset\{\mu\in\mathbb{R}^n:\mu_i>0,\ \sum_i\mu_i=1\}$ there is an $\varepsilon_0>0$ such that for each $\mu\in K$ and $0<\varepsilon<\varepsilon_0$ the planar Newtonian relative equilibria with masses $(1,\varepsilon\mu_1,\ldots,\varepsilon\mu_n)$ form finitely many direct similarity classes. This includes families in which satellites coalesce in the limit.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

In the planar Newtonian $(n+1)$-body problem, bodies of masses $m_0,\ldots,m_n>0$ at distinct positions $x_i\in\R^2$ satisfy
\[
  \ddot x_i=\sum_{j\ne i}m_j\frac{x_j-x_i}{|x_j-x_i|^3},\qquad
  c=\frac{\sum_{i=0}^n m_i x_i}{\sum_{i=0}^n m_i}.
\]
A configuration is central if these accelerations equal $-\lambda(x_i-c)$ for a common $\lambda>0$. It can then rotate rigidly about the centre of mass $c$ at angular speed $\sqrt{\lambda}$, giving a relative equilibrium. Translation and dilation set $c=0$ and $\lambda=1$. Direct similarity now reduces to rotation. We keep the labels and distinguish mirror images unless a rotation identifies them.

Suppose that one mass is dominant. For fixed positive ratios of the remaining masses, are there only finitely many classes at each sufficiently small positive total satellite mass? We first study the angular equations at zero satellite mass and then return to the full equations, allowing several satellites to approach the same point.

Fix $n\ge2$ and $\mu_1,\ldots,\mu_n>0$. Following Corbera, Cors, Llibre and Moeckel~\cite[\S2]{CCLM15}, we call $\bar x$ a \emph{relative equilibrium of the planar $(1+n)$-body problem} if it is the limit of normalized relative equilibria with masses $(1,\varepsilon_k\mu_1,\ldots,\varepsilon_k\mu_n)$ along a sequence $\varepsilon_k\to0^+$. Here the ratios are fixed.

In a collision-free limit the primary is at the origin and the satellites occupy distinct points $q_i=(\cos\theta_i,\sin\theta_i)$ on the unit circle, with $\theta_i\in\R/2\pi\mathbb Z$. Write $r_{ij}(\theta)=|q_j-q_i|$. The rescaled tangential equations yield the angular equations of G.~R.~Hall~\cite[\S2, (6)--(7)]{Moe94}, \cite[\S2, (5)--(6)]{CCLM15},
\begin{equation}\label{hall}
   \sum_{j\ne i}\mu_j\sin(\theta_j-\theta_i)(r_{ij}(\theta)^{-3}-1)=0,
                         \qquad 1\le i\le n .
\end{equation}
Hall's potential~\cite[(7)]{Moe94}, also given just after (6) in~\cite{CCLM15}, is
\begin{equation}\label{angpot}
             V(\theta)=\sum_{i<j}\mu_i\mu_j(r_{ij}(\theta)^{-1}+r_{ij}(\theta)^2/2).
\end{equation}
Indeed, $\partial r_{ij}/\partial\theta_i=-\sin(\theta_j-\theta_i)/r_{ij}$, so $\partial V/\partial\theta_i=\mu_i T_i$ for the left side $T_i$ of~\eqref{hall}. Thus $\sum_i\mu_i T_i=0$ by rotation invariance.

Every collision-free limit gives an angular solution. Conversely, a critical point of $V$ that is nondegenerate modulo rotation admits a branch of positive-mass relative equilibria converging to it~\cite[Prop.~1]{CCLM15}. Degeneracies occur already for three satellites as the mass ratios vary~\cite{CCLM15}. We need no converse at such a point.

\begin{theorem}\label{th:hall}
For $n\ge2$ and fixed $\mu_i>0$, the labelled collision-free solutions of~\eqref{hall} on the circle form finitely many rotation classes. With $\theta_1=0$, each such solution with positive chord lengths is isolated in the complex signed equations~\eqref{hall-chords} and~\eqref{hall-complex}. In particular the collision-free limits for these mass ratios form finitely many rotation classes.
\end{theorem}

For the full problem write $\Delta^\circ=\{\mu\in\R^n:\mu_i>0,\ \sum_i\mu_i=1\}$, so $\varepsilon$ is the total satellite mass.

\begin{theorem}\label{th:small}
Fix $n\ge2$ and a compact set $K\subset\Delta^\circ$. There exists $\varepsilon_0(n,K)>0$ such that for every $\mu\in K$ and $0<\varepsilon<\varepsilon_0(n,K)$ the planar Newtonian problem with masses $(1,\varepsilon\mu_1,\ldots,\varepsilon\mu_n)$ has only finitely many labelled relative equilibria up to direct similarity.
\end{theorem}

The key to Theorem~\ref{th:hall} is that two angular moments vanish on any complex solution curve. This removes the quadratic term of~\eqref{angpot} along the curve. The remaining potential has positive definite Hessian at a physical point on a rotation slice. For Theorem~\ref{th:small} we resolve each cluster at scale $\varepsilon^{1/3}$ and eliminate its internal variables. Each limiting site then carries the sum of the mass parameters of its members. Complex isolation gives local finiteness even when the site equations have a multiple zero.

\subsection*{Related results}
Casasayas, Llibre and Nunes~\cite{CLN94} obtained a lower bound for the angular count. Renner and Sicardy~\cite[(9)]{RS04} also considered the inverse problem of finding masses for prescribed angles. Here we prescribe the masses and bound the number of angular solutions.

For the full problem, $n=2$ is the classical three-body case. For $n=3$ and $4$, respectively, finiteness for arbitrary positive masses follows from the four-body theorem of Hampton and Moeckel~\cite{HM06} and the five-body result of Liu and Liu~\cite{LL27a}. Generic finiteness on mass hyperplanes~\cite{LL27b} leaves open whether an entire prescribed mass path $\varepsilon\mapsto(1,\varepsilon\mu)$ lies in the exceptional set. Theorem~\ref{th:small} treats every positive ratio for arbitrarily many satellites and includes collinear configurations.

Moeckel~\cite[Props.~1--6]{Moe97} studied limits, small-mass clusters and continuation under nondegeneracy hypotheses. With several heavy bodies, Moczurad and Zgliczy\'nski~\cite[preprint, Thms.~8 and~11]{MZ22} locate the light bodies along convergent sequences and construct branches under nondegeneracy assumptions on the heavy configuration, the restricted equilibrium and the induced configuration. For a single primary the restricted equilibria fill a circle. The angular variables along this circle must therefore be retained.

\section{Two angular moments}\label{sec:moments}

Identify the plane with $\mathbb{C}$ via $(u,v)\mapsto u+\ii v$. On the physical unit circle the position $q_i=(\cos\theta_i,\sin\theta_i)$ has complex coordinate $q_i=\exp(\ii\theta_i)$. In the complexified equations we use $q_i$ as a complex variable and fix $q_1=1$. Over the open set $q_i\ne0$, $q_i\ne q_j$, adjoin a square root $r_{ij}=r_{ji}$ for each unordered pair, with
\begin{equation}\label{hall-chords}
 r_{ij}^2=2-q_j/q_i-q_i/q_j,\qquad
 s_{ij}=(q_j/q_i-q_i/q_j)/(2\ii).
\end{equation}
This cover is finite and unramified. Each quadratic is monic and $2-q_j/q_i-q_i/q_j=-(q_i-q_j)^2/(q_iq_j)\ne0$, so $2r_{ij}\ne0$ and the holomorphic implicit function theorem gives local branches. On the cover, \eqref{hall} becomes
\begin{equation}\label{hall-complex}
 \sum_{j\ne i}\mu_j s_{ij}\bigl(r_{ij}^{-3}-1\bigr)=0,
 \qquad 1\le i\le n.
\end{equation}
We call \eqref{hall-chords} and \eqref{hall-complex} the \emph{signed equations} because either of the two square roots in \eqref{hall-chords} is allowed for each $r_{ij}$. At a physical solution, $|q_i|=1$ for every $i$ and $r_{ij}>0$ for every pair.

Define the two angular moments on the cover by
\[
                      P=\sum_i\mu_iq_i,\qquad Q=\sum_i\mu_i/q_i.
\]
At a physical point $Q=\overline P$. In the complex equations both are rational functions, with no conjugation imposed.

\subsection{An irreducible solution curve}\label{subsec:solution-curve}

Let $W$ be the open subset of affine $(q,r)$-space with $q_1=1$ on which $q_i\ne0$, $q_i\ne q_j$ and $r_{ij}\ne0$ for distinct indices. The signed equations define a relatively closed algebraic set $Z$ in $W$. Its finitely many irreducible components~\cite[I, Prop.~1.5]{Har77} are relatively closed also in the Euclidean topology. If $p$ is nonisolated in $Z$, one component $Y$ contains $p$ and a sequence of distinct points converging to $p$. In particular $\dim Y\ge1$.

If $\dim Y>1$, choose a nonconstant coordinate $w$ on $Y$ and cut its affine closure by $w=w(p)$. Every component of the intersection has dimension $\dim Y-1$ by the hypersurface case of the dimension theorem~\cite[I, proof of Prop.~7.1, p.~48]{Har77}. Take a component through $p$ and intersect it with $W$. This nonempty open subset has the same dimension and lies in $Y$. Iteration yields an irreducible curve $C\subset Z$ through $p$, whether or not $p$ is smooth.

\subsection{The projective model and local orders}
\label{subsec:moment-orders}

\begin{lemma}\label{lem:moments}
With $q_1=1$, both $P$ and $Q$ vanish identically on every irreducible algebraic curve $C\subset Z\subset W$.
\end{lemma}
\begin{proof}
Normalize the projective closure of $C$. Its smooth projective model $X$ is a compact connected Riemann surface~\cite[I, Cor.~6.11, II, Ex.~3.8, and App.~B, \S1]{Har77}. All $q_i$ and $r_{ij}$ are nonzero meromorphic functions on this one surface, and the signed equations hold in $\mathbb{C}(X)$. At least one $q_i$ varies, since a fixed tuple of positions has only finitely many lifts to the cover.

At any $x\in X$ take a local parameter $t$ and denote the Laurent order by $\operatorname{ord}_x$, with $\operatorname{ord}_x(0)=+\infty$. Write
\[
 q_i(t)=\alpha_i t^{k_i}(1+O(|t|)),\qquad
 k_i=\operatorname{ord}_x(q_i),\qquad \alpha_i\in\mathbb{C}\setminus\{0\}.
\]
Set
\[
                   a=\min_i k_i,\qquad b=\max_i k_i.
\]
Since $q_1=1$, we have $a\le0\le b$. We claim that
\begin{equation}\label{orders}
 \operatorname{ord}_x(Q)\ge-a,\qquad \operatorname{ord}_x(P)\ge b.
\end{equation}

Choose a leading coefficient $\alpha$ among the $q_i$ of order $a$. Let $A=\{i:k_i=a,\ \alpha_i=\alpha\}$. Every term $s_{ij}/r_{ij}^3$ with $i\in A$, $j\notin A$ is regular. To see this, put $z=q_j/q_i$ and $d=k_j-a=\operatorname{ord}_x(z)\ge0$. If $d>0$, then $z^{-1}$ has order $-d$ and is the unique term of lowest order in both expressions in \eqref{hall-chords}. Hence $\operatorname{ord}_x(s_{ij})=\operatorname{ord}_x(r_{ij}^{\,2})=-d$ and $\operatorname{ord}_x(r_{ij})=-d/2$. It follows that
\[
 \operatorname{ord}_x\bigl(s_{ij}/r_{ij}^{\,3}\bigr)=-d+3d/2=d/2>0.
\]
If $d=0$, then $z(x)=\gamma=\alpha_j/\alpha$. The choice of $A$ gives $\gamma\ne0,1$. Now $s_{ij}$ is regular and $r_{ij}^{\,2}(x)=2-\gamma-\gamma^{-1}=-(\gamma-1)^2/\gamma\ne0$. Thus $\operatorname{ord}_x(r_{ij})=0$ and $\operatorname{ord}_x(s_{ij}/r_{ij}^{\,3})\ge0$.

Multiply the $i$th equation of \eqref{hall-complex} by $\mu_i$ and sum over $i\in A$. Terms with both indices in $A$ cancel, since $s_{ji}=-s_{ij}$ and $r_{ji}=r_{ij}$. With $s_{ii}=0$, this gives
\[
 \sum_{i\in A,\ j\notin A}\mu_i\mu_j\frac{s_{ij}}{r_{ij}^{\,3}}
       =\sum_{i\in A,\ j}\mu_i\mu_j s_{ij}.
\]
The left side is regular by the two cases above. To express the right side in terms of the moments, use \eqref{hall-chords} to obtain
\[
 2\ii\sum_{i\in A,j}\mu_i\mu_j s_{ij}
       =P\sum_{i\in A}\frac{\mu_i}{q_i}-Q\sum_{i\in A}\mu_iq_i .
\]
By definition $\operatorname{ord}_x(P)\ge a$. Each reciprocal $1/q_i$ with $i\in A$ has order $-a$, so the first product on the right has order at least zero. In the second product, $\sum_{i\in A}\mu_i q_i$ has order exactly $a$ because its leading coefficient is $\alpha\sum_{i\in A}\mu_i\ne0$. Since the left side and the first product are regular, the second product is also regular. Thus $\operatorname{ord}_x(Q)+a\ge0$.

Replace each $q_i$ by $1/q_i$ and keep each $r_{ij}$ fixed. This preserves \eqref{hall-chords} and \eqref{hall-complex}, with $s_{ij}$ changing sign. The new minimum order is $-b$, and the new moment $Q$ is the original $P$. Applying the bound just proved gives $\operatorname{ord}_x(P)\ge b$.

By~\eqref{orders}, $P$ and $Q$ have no poles on $X$ and are constant. A nonconstant $q_i$ has both a pole and a zero on $X$. At the pole $a<0$, forcing $Q=0$, and at the zero $b>0$, forcing $P=0$.
\end{proof}

\subsection{Complex isolation}

\begin{proof}[Proof of Theorem~\ref{th:hall}]
Suppose a physical solution $p$ is nonisolated in the complex solution set $Z$ of \eqref{hall-chords} and \eqref{hall-complex}. Take an irreducible solution curve $C$ through $p$ as constructed in \S\ref{subsec:solution-curve}. On this curve Lemma~\ref{lem:moments} gives, for every $i$,
\[
                        \sum_j\mu_j s_{ij}
                         =(P/q_i-Qq_i)/(2\ii)=0 .
\]
By \eqref{hall-complex}, the inverse-chord torques $\sum_{j\ne i}\mu_j s_{ij}r_{ij}^{-3}$ also vanish on $C$. In local angular coordinates near $p$, multiplying each torque by $\mu_i$ gives $\partial U_0/\partial\theta_i$ for $U_0=\sum_{i<j}\mu_i\mu_j/r_{ij}$.

Near the physical point use local angles in the given cyclic order. For an oriented separation $0<t<2\pi$, write
\[
 h(t)=\frac1{2\sin(t/2)},\qquad
 h''(t)=\frac{1+\cos^2(t/2)}{8\sin^3(t/2)}>0 .
\]
For each $i<j$ let $t_{ij}\in(0,2\pi)$ represent $\theta_j^*-\theta_i^*$ at $p$. Vary the angles along $\theta^*+s\xi$ with $\xi\in\R^n$ and $\xi_1=0$. Then
\[
 \left.\frac{d^2}{ds^2}U_0(\theta^*+s\xi)\right|_{s=0}=
 \sum_{i<j}\mu_i\mu_j h''(t_{ij})(\xi_i-\xi_j)^2 .
\]
If $\xi\ne0$, a term for some $(1,j)$ is strictly positive. Thus the Hessian of $U_0$ on this slice is positive definite.

Local inverses of $q_i=\exp(\ii\theta_i)$ and the chord branches through the positive roots give holomorphic coordinates $\theta_2,\ldots,\theta_n$. The Jacobian of the free angular gradient of $U_0$ is the same invertible Hessian. The holomorphic inverse function theorem isolates $p$ as a critical point of $U_0$, contradicting the presence of the curve $C$ through $p$.

Indeed every irreducible complex algebraic variety is connected in the Euclidean topology~\cite[App.~B, \S1]{Har77}. Thus a curve through $p$ cannot have $p$ as an isolated point, and each isolated point of $Z$ is a whole irreducible component. There are finitely many such components. The assertion for actual collision-free limits follows from~\eqref{hall}.
\end{proof}

\subsection*{Counting angular solutions}
Let $H_n(\mu)$ count labelled collision-free solutions of~\eqref{hall} modulo rotation. Then
\[
  (n-1)!\le H_n(\mu)\le 10^{n-1}4^{\binom n2}.
\]
The lower bound is due to Casasayas, Llibre and Nunes~\cite[Thm.~3.2, p.~279]{CLN94}. Each cyclic order gives a bounded chamber with $\theta_1=0$ and all other angles in $(0,2\pi)$. The potential tends to infinity at its boundary and has an interior minimum. This counts angular solutions regardless of their realizability as limits.

For the upper bound put $(c_1,d_1)=(1,0)$ and impose $c_i^2+d_i^2=1$ over $\mathbb C$ for $i>1$. The change of variables
\[
  q_i=c_i+\ii d_i,\qquad q_i^{-1}=c_i-\ii d_i,\qquad y_{ij}=1/r_{ij}
\]
has the regular inverse
\[
  c_i=(q_i+q_i^{-1})/2,\qquad d_i=(q_i-q_i^{-1})/(2\ii),\qquad r_{ij}=1/y_{ij}.
\]
In these coordinates $s_{ij}=c_i d_j-d_i c_j$, and the remaining equations are
\begin{align*}
 y_{ij}^2\big((c_i-c_j)^2+(d_i-d_j)^2\big)&=1 &&(i<j),\\
 \sum_{j\ne i}\mu_j(c_i d_j-d_i c_j)(y_{ij}^3-1)&=0 &&(i>1).
\end{align*}
The chord equations exclude collisions and force $y_{ij}\ne0$. The first torque follows from $\sum_i\mu_i T_i=0$. The two systems are thus isomorphic, so each physical point is still complex isolated.

There are $n-1$ quadrics, $\binom n2$ quartics and $n-1$ equations of degree at most five. Homogenize and intersect successively. A component contained in the next hypersurface keeps its degree. For a proper cut, the sum of the new degrees is at most the old degree times the hypersurface degree~\cite[I, Thm.~7.7, p.~53]{Har77}. The resulting product bounds the number of isolated affine points even if other components have positive dimension. For real algebraic masses given exactly, real algebraic elimination~\cite{BPR06} can enumerate the solutions with $y_{ij}>0$.

For $n=2$ the three separations are $\pi/3,\pi,5\pi/3$. For $n\ge3$, Chen, Bi and Yang~\cite[Thm.~4.2]{CBY23} classified the regular polygons satisfying~\eqref{hall}. In cyclic order the masses must all coincide for odd $n$ and must be constant on each of the two alternating sets for even $n$. These conditions are also sufficient.

\subsection*{Rational inverse powers}
For a pair potential $r^{-\beta}+\kappa r^2/2$ with $\beta=a/b\in\mathbb Q_{>0}$, $a,b$ positive integers, and $\kappa\in\R\setminus\{0\}$, the angular solutions are again finite modulo rotation, and each physical solution is complex isolated after fixing rotation. The case $\kappa=\beta$ is the homogeneous coorbital potential of Deng, Hampton and Wang~\cite[pp.~2081--2082]{DHW22} with $s=\beta+2$, multiplied by $\beta$.

Adjoin $z_{ij}=z_{ji}$ with $z_{ij}^{b}=r_{ij}$, choosing the positive root at a physical point. This is again a finite unramified cover. Replace $r_{ij}^{-3}-1$ in~\eqref{hall-complex} by $\beta z_{ij}^{-a}r_{ij}^{-2}-\kappa$. On the smooth model of a solution curve, a pair across the cut of order difference $d>0$ in the proof of Lemma~\ref{lem:moments} gives
\[
  \operatorname{ord}_x(s_{ij}z_{ij}^{-a}r_{ij}^{-2})
       =-d+\frac{ad}{2b}+d=\frac{\beta d}{2}>0 .
\]
When $d=0$ the two leading coefficients differ across the cut, so both roots are units there. The same cancellation and division by $\kappa\ne0$ give~\eqref{orders}. Thus both moments vanish. For $h_\beta(t)=(2\sin(t/2))^{-\beta}$ we have
\[
 \frac{h_\beta''}{h_\beta}=(\log h_\beta)''+((\log h_\beta)')^2
       \ge\frac{\beta}{4}\csc^2(t/2)>0\qquad(0<t<2\pi).
\]
The Hessian argument applies on the positive branch. This extension concerns the angular system alone. The degree bound above and Theorem~\ref{th:small} concern the Newtonian case.

\section{Clusters near a dominant mass}\label{sec:clusters}

Use the normalization $c=0$, $\lambda=1$ and write $q_i=x_i-x_0=R_i(\cos\theta_i,\sin\theta_i)$ for $1\le i\le n$. Put $d_{ij}=|q_i-q_j|$, $S=\sum_i\mu_i q_i$ and $M=\sum_i\mu_i$. The centre-of-mass condition and the moment of inertia give
\[
  x_0=-\frac{\varepsilon S}{1+\varepsilon M},\qquad
  I=\sum_{i=0}^n m_i|x_i|^2
    =\varepsilon\sum_{i=1}^n\mu_iR_i^2-\frac{\varepsilon^2|S|^2}{1+\varepsilon M}.
\]
The Newtonian potential plus $I/2$ on the centre-of-mass slice is
\begin{equation}\label{F}
 F_\varepsilon=
 \varepsilon\sum_i\mu_i(R_i^{-1}+R_i^2/2)
 +\varepsilon^2\sum_{i<j}\frac{\mu_i\mu_j}{d_{ij}}
 -\frac{\varepsilon^2}{2(1+\varepsilon M)}
                \left|\sum_i\mu_iq_i\right|^2 .
\end{equation}
The $q_i$ parametrize the slice bijectively. The full gradient annihilates translations there, since internal forces cancel and $\sum m_i x_i=0$. Hence stationarity of~\eqref{F} gives all normalized equations, including the primary's equation.

For each fixed positive mass vector, differentiation gives
\begin{equation}\label{angular-full}
 \frac{\partial_{\theta_i}F_\varepsilon}{\varepsilon^2\mu_i R_i}
   =\sum_{j\ne i}\mu_j R_j\sin(\theta_j-\theta_i)
        \left(d_{ij}^{-3}-\frac{1}{1+\varepsilon M}\right).
\end{equation}
In a collision-free limit with $R_i\to1$, setting the right side equal to zero gives~\eqref{hall}.

\begin{lemma}\label{lem:scale}
Take any sequence of normalized relative equilibria with $\varepsilon\downarrow0$ and $\mu\in K$, and put $\eta=\varepsilon^{1/3}$. Along a subsequence $\mu\to\mu^*\in K$, all positions converge and
\[
 R_i=1+O(\eta),\qquad d_{ij}\ge c_0\eta\quad(i\ne j)
\]
for a constant $c_0>0$ on this subsequence. Satellites with a common limiting direction have angular spread $O(\eta^3)$.
\end{lemma}
\begin{proof}
Project the configuration on a line through a diameter. A largest gap $g$ between successive projections divides the bodies into two sets. Their mean accelerations, weighted by mass, differ in projection by at least $g$, by the normalized force equations. Internal forces cancel and crossed accelerations give an upper bound $(1+\varepsilon M)/g^2$. The diameter is therefore at most $n(1+\varepsilon M)^{1/3}$.

Here is a local form of the same estimate. Let $B$ have $k\ge2$ members, mass $m_B$, and diameter $\rho$. Suppose the exterior field has Lipschitz constant $L$ on its convex hull. A gap of size at least $\rho/(k-1)$ in the direction of an internal diameter cuts $B$ into two parts of masses $u,v$. The difference of their mean internal accelerations has a projected component of size at least
\[
        (u^{-1}+v^{-1})uv\,\frac{\rho}{(k-1)\rho^3}.
\]
The total mean accelerations differ by at most $\rho$ and the exterior means by at most $L\rho$. Consequently
\begin{equation}\label{gap}
                         m_B\le(k-1)(1+L)\rho^3 .
\end{equation}

Pass to a subsequence on which $\mu\to\mu^*\in K$ and all positions converge. The diameter bound and $c=0$ give bounded positions. If a satellite converged to the primary, take for $B$ all bodies with that limit. The exterior field has bounded derivative on their convex hull and $m_B\ge1$, contradicting~\eqref{gap}.

Arrange also that every $d_{ij}/\eta$ has a limit in $[0,\infty]$. Group satellites by the equivalence relation $d_{ij}=o(\eta)$. A nonsingleton class has diameter $o(\eta)$, so each outside satellite is at distance at least a fixed multiple of $\eta$ from its convex hull. Its mass is $O(\eta^3)$, giving a bounded field derivative there. The primary stays a definite distance away. Since $m_*=\min_{\mu\in K,i}\mu_i>0$, \eqref{gap} would give
\[
  \eta^3m_*\le m_B\le(k-1)(1+L)o(\eta^3),
\]
a contradiction. This proves the separation bound.

Satellite interactions now contribute $O(\eta^3/\eta^2)=O(\eta)$ to each satellite's acceleration. The radial derivative of~\eqref{F}, divided by $\varepsilon\mu_i$, gives $R_i-R_i^{-2}=O(\eta)$, since the centre-of-mass correction is $O(\varepsilon)$. The function $R-R^{-2}$ vanishes at $1$ with derivative $3$, so $R_i=1+O(\eta)$.

Partition the satellites by limiting direction. In a nonsingleton block of diameter $\rho\to0$, unwrap the angles in a short interval. Choose $i$ at the smallest angle in~\eqref{angular-full}. The exterior terms are bounded and the internal ones nonnegative. For positive angular spread $\omega$, a term at the largest angle is at least $c_1\omega/\rho^3$ with $c_1>0$, since $\sin\omega\ge\omega/2$ for small $\omega$. Thus $\omega=O(\rho^3)$, also if $\omega=0$. The radial estimate gives
\[
  \rho\le C_1\eta+C_2\rho^3,\qquad
  \rho=O(\eta),\qquad \omega=O(\eta^3).
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:small}]
Consider a subsequence as in Lemma~\ref{lem:scale}. Let the $b$ blocks correspond to the distinct limiting directions. For each block $B$ use its mass-weighted mean angle $\phi_B$ in the unwrapped interval and write
\[
 R_i=1+\eta u_i,\qquad \theta_i=\phi_B+\eta v_i,\qquad
                      \sum_{i\in B}\mu_i v_i=0 .
\]
Eliminate one $v_i$ per block using the mean constraint, and fix one $\phi_B$ to remove rotation. This leaves $n$ radial variables, $n-b$ free $v$ variables and $b-1$ free site angles, in all $2n-1$ coordinates for $\eta>0$. The constraint varies analytically with $\mu$ near $\mu^*$.

The $u_i$ are bounded and $v_i=O(\eta^2)$. Pass to limits for all $u_i$. For a same-block pair,
\[
 \frac{d_{ij}^2}{\eta^2}=(u_i-u_j)^2+
   2(1+\eta u_i)(1+\eta u_j)
    \frac{1-\cos(\eta(v_i-v_j))}{\eta^2}.
\]
The right side extends analytically with value $(u_i-u_j)^2+(v_i-v_j)^2$ at $\eta=0$. At the limiting point $v=0$, the separation bound makes this value positive. Thus the limiting radial coordinates within each block are distinct.

Near this point use the analytic square root positive at the limit, writing $d_{ij}=\eta\sqrt{d_{ij}^2/\eta^2}$ for an internal distance. This continues the physical branch from $\eta>0$. For distinct blocks take the square root positive at their limiting distance. Squared norms are continued as bilinear sums of squares.

Take the derivatives of~\eqref{F} with respect to the $u_i$ and the free $v_i$ and divide by $\eta^5$. They extend analytically to $\eta=0$, since
\[
  \eta^3\big((1+\eta u)^{-1}+(1+\eta u)^2/2\big)
       =\tfrac32\eta^3+\tfrac32\eta^5u^2+O(\eta^6).
\]
An internal edge contributes $\eta^5$ times an analytic function. Exterior edges and the centre-of-mass correction start at order $\eta^6$. At $\eta=0$, $\mu=\mu^*$, the internal equations are the derivatives of
\[
 \sum_B\left(\frac32\sum_{i\in B}\mu_i^* u_i^2+
       \sum_{\substack{i<j\\i,j\in B}}
        \frac{\mu_i^*\mu_j^*}{\sqrt{(u_i-u_j)^2+(v_i-v_j)^2}}\right).
\]
At $v=0$ each radial ordering has one critical point in the $u$ variables. The potential there is strictly convex and tends to infinity at collisions and at infinity. The $v$ derivatives vanish at $v=0$. Within a block define
\[
             (Lw)_i=\sum_{\substack{j\ne i\\j\in B}}
                    \mu_j^*\frac{w_i-w_j}{|u_i-u_j|^3}.
\]
In the mass inner product $\langle w,z\rangle_*=\sum_{i\in B}\mu_i^* w_i z_i$ the Hessian at this critical point has diagonal blocks $3I+2L$ and $-L$, and zero mixed block. Indeed
\[
 \langle w,Lw\rangle_*=\sum_{\substack{i<j\\i,j\in B}}
       \frac{\mu_i^*\mu_j^*(w_i-w_j)^2}{|u_i-u_j|^3}.
\]
On real vectors the kernel consists of constants, removed in the $v$ variables by the mean constraint. Thus the internal Hessian is invertible, including for a singleton, which has no $v$ variable. The analytic implicit function theorem solves for $u,v$ in terms of the block angles, $\eta$ and $\mu$.

Differentiate~\eqref{F} with respect to the free block angles \emph{holding the internal coordinates fixed}. Neither the primary terms nor any internal distance depends on its block angle. Divide these derivatives by $\eta^6$, then substitute the internal solution. The division is analytic and chain-rule terms vanish by internal stationarity. At $\eta=0$, $\mu=\mu^*$, the remaining rows are the angular derivatives of
\[
          \sum_{B<D}\frac{\nu_B\nu_D}{|e_B-e_D|}
             -\frac12\left|\sum_B\nu_B e_B\right|^2,\qquad
          \nu_B=\sum_{i\in B}\mu_i^*,\quad
          e_B=(\cos\phi_B,\sin\phi_B),
\]
where the blocks have any fixed ordering. The identity
\[
  \sum_{B<D}\nu_B\nu_D|e_B-e_D|^2
   =\left(\sum_B\nu_B\right)^2-\left|\sum_B\nu_B e_B\right|^2
\]
shows that this potential equals~\eqref{angpot} for the block masses minus $(\sum_B\nu_B)^2/2$. For $b=1$ no angular equations remain. For $b\ge2$ rotation invariance recovers the omitted derivative. The limiting site angles are distinct, the masses $\nu_B$ positive and the chords on their physical branches. Theorem~\ref{th:hall} therefore isolates the limiting zero in the free complex site angles.

For $b\ge2$ take a small closed ball about this zero inside the coordinate domain. Its boundary is free of zeros and remains so for nearby parameters by compactness. For each such parameter the common zeros in the ball form a compact analytic subset of its interior. Its irreducible components are locally finite, hence finite in number by compactness. Each coordinate is constant on each component by the maximum principle. This gives a finite fibre in the ball even for a multiple limiting zero. For $b=1$ the internal implicit function theorem alone gives local finiteness.

If Theorem~\ref{th:small} failed, there would be $\eta_j\to0^+$ and $\mu^{(j)}\in K$ with infinitely many physical classes for each $j$. Place the first satellite on the positive horizontal ray from the primary and adjoin positive inverse distances. Each fixed fibre is semialgebraic, so an infinite fibre has a nonisolated point. Select one such point per fibre. The preceding argument applies to a subsequence with a common limiting mass vector, fixed blocks and fixed radial orderings. At positive $\eta_j$ the local coordinates above are invertible modulo rotation. Local finiteness contradicts the choice of points.
\end{proof}

For each \emph{fixed} $\mu\in\Delta^\circ$ the number of physical classes is constant on some interval $0<\varepsilon<\varepsilon_1(\mu)$. Indeed the same rotation slice and inverse distances give a semialgebraic family over $\varepsilon$. Take a cylindrical decomposition~\cite{BPR06} with $\varepsilon$ first. Over a sufficiently short interval adjacent to zero the fibres are finite by Theorem~\ref{th:small}, so every cell there is a graph over the interval. This gives a constant count for that $\mu$. Only the finiteness threshold in Theorem~\ref{th:small} is asserted to be uniform on $K$.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\urlstyle{same}


\begin{thebibliography}{CCLM15}
\bibitem[BPR06]{BPR06}
S.~Basu, R.~Pollack and M.-F.~Roy, \emph{Algorithms in Real Algebraic Geometry}, 2nd ed., Algorithms and Computation in Mathematics, vol.~10, Springer, Berlin, 2006. \url{https://doi.org/10.1007/3-540-33099-2}.
\bibitem[CLN94]{CLN94}
J.~Casasayas, J.~Llibre and A.~Nunes, \emph{Central configurations of the planar $1+N$ body problem}, Celestial Mech. Dynam. Astronom. \textbf{60} (1994), 273--288. \url{https://doi.org/10.1007/BF00693325}.
\bibitem[CBY23]{CBY23}
J.~Chen, P.~Bi and M.~Yang, \emph{Regular polygon central configuration of the planar $1+N$-body problem}, preprint, Research Square, version~1, 2023. \url{https://doi.org/10.21203/rs.3.rs-2459342/v1}.
\bibitem[CCLM15]{CCLM15}
M.~Corbera, J.~Cors, J.~Llibre and R.~Moeckel, \emph{Bifurcation of relative equilibria of the $(1+3)$-body problem}, SIAM J. Math. Anal. \textbf{47} (2015), 1377--1404. \url{https://doi.org/10.1137/140978661}.
\bibitem[DHW22]{DHW22}
Y.~Deng, M.~Hampton and Z.~Wang, \emph{Symmetry and asymmetry in the $1+N$ coorbital problem}, SIAM J. Appl. Dyn. Syst. \textbf{21} (2022), 2080--2095. \url{https://doi.org/10.1137/22M1475053}.
\bibitem[HM06]{HM06}
M.~Hampton and R.~Moeckel, \emph{Finiteness of relative equilibria of the four-body problem}, Invent. Math. \textbf{163} (2006), 289--312. \url{https://doi.org/10.1007/s00222-005-0461-0}.
\bibitem[Har77]{Har77}
R.~Hartshorne, \emph{Algebraic Geometry}, Graduate Texts in Mathematics, vol.~52, Springer-Verlag, New York, 1977, corrected eighth printing, 1997. \url{https://doi.org/10.1007/978-1-4757-3849-0}.
\bibitem[LL27a]{LL27a}
K.~Liu and Y.~Liu, \emph{Squared radii and finiteness of planar five-body central configurations}, preprint, \href{https://hexagonmath.org/2701.00174v1}{Hexagon:2701.00174v1}, 2027.
\bibitem[LL27b]{LL27b}
K.~Liu and Y.~Liu, \emph{Generic finiteness on mass hyperplanes for planar Newtonian central configurations}, preprint, \href{https://hexagonmath.org/2701.00179v1}{Hexagon:2701.00179v1}, 2027.
\bibitem[MZ22]{MZ22}
M.~Moczurad and P.~Zgliczy\'nski, \emph{Central configurations on the plane with $N$ heavy and $k$ light bodies}, Commun. Nonlinear Sci. Numer. Simul. \textbf{114} (2022), 106533. Preprint version, \href{https://arxiv.org/abs/2109.09110v1}{arXiv:2109.09110v1} [math.DS], 2021. \url{https://doi.org/10.1016/j.cnsns.2022.106533}.
\bibitem[Moe94]{Moe94}
R.~Moeckel, \emph{Linear stability of relative equilibria with a dominant mass}, J. Dynam. Differential Equations \textbf{6} (1994), 37--51. \url{https://doi.org/10.1007/BF02219187}.
\bibitem[Moe97]{Moe97}
R.~Moeckel, \emph{Relative equilibria with clusters of small masses}, J. Dynam. Differential Equations \textbf{9} (1997), 507--533. \url{https://doi.org/10.1007/BF02219396}.
\bibitem[RS04]{RS04}
S.~Renner and B.~Sicardy, \emph{Stationary configurations for co-orbital satellites with small arbitrary masses}, Celestial Mech. Dynam. Astronom. \textbf{88} (2004), 397--414. \url{https://doi.org/10.1023/B:CELE.0000023420.80881.67}.
\end{thebibliography}
\end{document}